\documentclass[runningheads]{llncs}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Func}{\operatorname{Func}}
\newcommand{\Perm}{\operatorname{Perm}}
\newcommand{\Unif}{\operatorname{Unif}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\epsq}{\varepsilon_q}
\newcommand{\prp}{\mathrm{prp}}
\newcommand{\sprp}{\mathrm{sprp}}
\newcommand{\Span}{\operatorname{span}}
\begin{document}
\title{Classical Round Bounds for Generalized Feistel Networks}
\titlerunning{Classical Round Bounds for Generalized Feistel Networks}
\author{Chongxu Ren\,\orcidlink{0009-0006-6230-3375}}
\authorrunning{C. Ren}
\institute{Department of Computer Science and Technology, Tsinghua University, Beijing, China\\
\email{rcx23@mails.tsinghua.edu.cn}}
\maketitle
\begin{abstract}
We study the number of rounds sufficient for pseudorandomness and strong pseudorandomness of generalized Feistel networks under adaptive classical queries. Each network operates on \(d\ge4\) branches of \(n\) bits and uses independent uniform random functions. For \(q\) queries, we bound the strong pseudorandom permutation advantage by \(O_d(q^2/2^n)\) in \(d(d-1)+2\) rounds for Type~1 and, for even \(d\), in \(d+2\) rounds for Type~2. Inversion and grouping give \(d+1\), \(d(d-1)+2\), and \(d+1\) rounds for Types~3, 4, and~5, respectively. For the cyclic source-heavy and target-heavy networks, \(d+2\) and \(2d\) rounds suffice, respectively. At even widths, a linear conjugacy gives a common \(2d\)-round bound for the SM4-like and MARS-like networks. We derive forward bounds from a rank condition on the contributions of the round functions to the output. For two-sided queries, we lower-bound the probability of a prescribed transcript by constructing a consistent assignment of round-function values over an extension of the word space.
\end{abstract}
\section{Introduction}

Luby and Rackoff~\cite{LR88} showed that three rounds of a balanced Feistel network suffice for pseudorandomness and four rounds suffice for strong pseudorandomness. The latter notion allows the adversary to query both the permutation and its inverse. For independent uniform random functions on \(n\) bits, both results give distinguishing advantage \(O(q^2/2^n)\) for \(q\) adaptive queries~\cite[Lemma~7]{MV00}. For generalized Feistel networks the number of rounds required to obtain such a bound depends on the number of branches and on the arrangement of the round functions.

Zheng, Matsumoto and Imai~\cite{ZMI89} introduced three generalized Feistel networks on \(d\) branches. The three constructions have the same cyclic permutation of the branches. In each round, Type~1 updates one branch, Type~2 updates every other branch, and Type~3 updates all but one branch. Their respective forward bounds are \(2d-1\), \(d+1\), and \(d+1\) rounds. Hoang and Rogaway~\cite[Appendix~D]{HR10} introduced Types~4 and~5 in their analysis of the inverses of Types~1 and~3. The distinction between the two directions is particularly pronounced for Type~1. During encryption, each round after the first reads the branch updated in the preceding round. During decryption, the same sequence of updates is executed in reverse order.

For strong pseudorandomness, several results trade the number of rounds for the number of queries covered by the bound. Hoang and Rogaway~\cite{HR10} and Shen, Guo and Wang~\cite{SGW20} established security beyond the birthday bound by coupling. At the birthday bound, the Type~1 estimate of Shen et al.~\cite[Theorem~5]{SGW20} specializes to \(d^2+d-1\) rounds. Chen et al.~\cite[Table~3]{Chen26} report \(d^2\) rounds for each of the widths considered in their table. For Type~2, the estimate of Moriai and Vaudenay~\cite[Lemma~10]{MV00} gives \(2d\) rounds when the \(d/2\) simultaneous function calls are counted as one round. We consider the common regime in which \(d\) is fixed and the advantage is bounded by \(O_d(q^2/2^n)\) uniformly in the query budget.

\subsection{Our results}

We prove strong pseudorandomness for \(d(d-1)+2\) rounds of Type~1 and \(d+2\) rounds of Type~2, where \(d\ge4\) and Type~2 requires even \(d\). These bounds hold for independent private random functions and adaptive classical access to the construction. The Type~1 bound also applies to Type~4 by inversion. One round of Type~5 is equivalent, up to rotations, to \(d-1\) successive Type~1 rounds. Consequently \(d+1\) rounds suffice for strong pseudorandomness of both Types~3 and~5.

A second class of examples distinguishes three ways to update a branch from the remaining \(d-1\) branches. A contracting Feistel round may evaluate a random function on the entire tuple, add the outputs of \(d-1\) independent functions of individual branches, or evaluate one function on the XOR of the branches. Guo and Song~\cite{GS24} proved a \(d+1\)-round bound for the first construction. For the other two constructions, the cyclic source-heavy network and the SM4-like network, we obtain \(d+2\) and \(2d\) rounds, respectively, with even \(d\) in the latter case. Table~\ref{tab:rounds} gives the corresponding forward bounds and includes the target-heavy network, the MARS-like network and Nyberg's reflected matching.

\subsection{Proof overview}

For a fixed sequence of updates, the output is the sum of the input and a linear combination of the round-function values. Each argument to a round function is itself a linear combination of input words and earlier function values. In the forward experiment we associate with each call a collection of input forms whose evaluations determine its argument once the functions are fixed. If these forms determine the entire input, an auxiliary function indexed by their evaluations supplies an independent uniform value at each new input. A rank condition on the output coefficients of these values gives a uniform auxiliary output. A coupling bounds the probability that distinct indices yield the same actual argument.

For strong pseudorandomness a transcript prescribes both endpoints of every evaluation, including those initiated by inverse queries. The linear equations for the endpoints must be solved subject to a further condition. Whenever two rows of the transcript use the same argument at the same position, the corresponding function values must agree. We first establish that a solution over an extension of the word space suffices to lower-bound the probability of the transcript over the original space. This separates the counting argument from the construction of a consistent solution.

For several families the equations for the unknown function values reduce to equations on bipartite graphs. Each edge represents a prescribed sum of two values associated with its endpoints. In a forest these equations admit a solution for arbitrary edge labels. The main difficulty is to ensure that the resulting values are functions of the actual one-word arguments. In Type~2 we prove acyclicity by propagating parity constraints on consecutive coordinates of a transcript. In Type~1 we use a sequence of forests, one for each of the intermediate coordinates at the end of the first \(d\) rounds.

\paragraph{Organization.}
Section~\ref{sec:model} defines the constructions and states the round bounds. Sections~\ref{sec:forward} and~\ref{sec:mass} develop the rank condition and the transcript interpolation bound, respectively. Sections~\ref{sec:stars} and~\ref{sec:sweeps} treat the star networks, reflected matchings and single-call constructions. Sections~\ref{sec:t2} and~\ref{sec:t1} establish the two-sided bounds for Types~1--5. Section~\ref{sec:comparison} compares the results with earlier estimates under their respective query and component models.

\section{Preliminaries}\label{sec:model}

\paragraph{Notation.}
Let \(n\ge1\), \(V=\F_2^n\), and \(N=|V|=2^n\). A block \(x=(x_0,\ldots,x_{d-1})^\top\in V^d\) consists of \(d\) branches. Branch indices are taken modulo \(d\). Addition in \(V\) is bitwise XOR. Binary matrices act on \(V^d\) independently in each bit position. Let \(e_i\) denote the \(i\)-th coordinate column of \(\F_2^d\) and let \(\rho\) denote the left rotation, so that \((\rho x)_i=x_{i+1}\). For finite sets \(X,Y\), let \(\Func(X,Y)\) denote the set of functions from \(X\) to \(Y\) and let \(\Perm(X)\) denote the set of permutations of \(X\). We write \(\Unif(X)\) for the uniform distribution on \(X\).

\subsection{Round functions and security notions}

An elementary Feistel update \(i\to j\), with \(i\ne j\), maps \(x\) to \(x+e_j f(x_i)\) for \(f\in\Func(V,V)\). Since the update preserves \(x_i\), it is an involution for every \(f\). A round consists of a prescribed sequence of updates and a public permutation of the branches. Simultaneous updates use the values at the beginning of the layer. For example, a Type~1 round on four branches is the update \(0\to1\) followed by \(\rho\), hence
\[
 (x_0,x_1,x_2,x_3)\longmapsto (x_1+f(x_0),x_2,x_3,x_0).
\]

Let \(\mathcal W\) specify the public wiring of a network, including the order of the updates. For \(r\) rounds let \(L=L_{\mathcal W}(r)\) be the number of function calls per evaluation, counting simultaneous calls separately. Unless specified otherwise, the \(L\) functions are sampled independently according to
\[
 (f_1,\ldots,f_L)\ \sim\ \Unif\bigl(\Func(V,V)^L\bigr).
\]
For round permutations \(R_1,\ldots,R_r\) instantiated with these functions, write \(E_{\mathcal W,r}=R_r\circ\cdots\circ R_1\). All functions are sampled once and reused in both query directions. The adversary knows \(\mathcal W\) and has oracle access only to the external permutation in the allowed directions.

\begin{definition}[PRP and SPRP advantages]\label{def:adv}
Let \(E\) be a random permutation of \(V^d\) and let \(\Pi\sim\Unif(\Perm(V^d))\). The pseudorandom permutation (PRP) and strong pseudorandom permutation (SPRP) advantages are
\begin{align*}
 \Adv_E^{\prp}(q)&=\sup_{\mathcal A}\bigl|\Pr[\mathcal A^E=1]-\Pr[\mathcal A^\Pi=1]\bigr|,\\
 \Adv_E^{\sprp}(q)&=\sup_{\mathcal A}\bigl|\Pr[\mathcal A^{E,E^{-1}}=1]-\Pr[\mathcal A^{\Pi,\Pi^{-1}}=1]\bigr|.
\end{align*}
Each supremum ranges over computationally unbounded adversaries making at most \(q\) adaptive classical queries in total. The probabilities are over the sampled permutation and the coins of \(\mathcal A\).
\end{definition}

We refer to PRP and SPRP access as forward and two-sided access, respectively. For fixed \(d\) and a specified construction, \(r\) rounds suffice for \emph{birthday security} in experiment \(\nu\in\{\prp,\sprp\}\) if there exists a constant \(C\), independent of \(n,q\), such that
\begin{equation}\label{eq:birthday}
 \Adv_{E_{\mathcal W,r}}^\nu(q)\le C\,q^2/N
 \qquad(n\ge1,\ 0\le q\le N^d).
\end{equation}
Repeated queries and queries determined by earlier answers may be answered locally. Restricting \(q\) to \(N^d\) therefore entails no loss. The advantage tends to zero for \(q=o(2^{n/2})\). For the concrete estimates, put \(\epsq=\binom q2/N\).

\begin{lemma}[Composition and inversion]\label{lem:composition}
Let \(E\) and \(P\) be independent random permutations of \(V^d\). For either \(\nu\in\{\prp,\sprp\}\),
\[
 \Adv_{P\circ E}^{\nu}(q)\le\Adv_E^{\nu}(q),\qquad
 \Adv_{E\circ P}^{\nu}(q)\le\Adv_E^{\nu}(q).
\]
Both inequalities are equalities for fixed public \(P\). Moreover, \(\Adv_{E^{-1}}^{\sprp}(q)=\Adv_E^{\sprp}(q)\).
\end{lemma}
\begin{proof}
Given access to an oracle \(O\), sample \(P\) independently. For \(P\circ O\) answer a forward query \(x\) by \(P(O(x))\) and an inverse query \(y\) by \(O^{-1}(P^{-1}(y))\). Each simulation uses one oracle call. Conditional on \(P\), composition preserves the uniform law of \(\Pi\). The same argument with \(P\) applied on the input side gives the second inequality. For public \(P\), composition with \(P^{-1}\) gives the reverse inequalities. Exchanging the two oracles preserves the ideal experiment and replaces \(E\) by \(E^{-1}\) in the real experiment.
\end{proof}

\subsection{Cyclic generalized Feistel networks}\label{sec:families}

For a set \(J\subseteq\{1,\ldots,d-1\}\) define the simultaneous update
\[
 U_J(x)=x+\sum_{j\in J}e_j f_j(x_{j-1}).
\]
The subscript \(j\) denotes a position within a round. We suppress the round index on the functions. Evaluating the elementary updates in descending order of \(j\) preserves each entering argument and realizes \(U_J\). In particular, \(U_J\) is a permutation.

\begin{definition}[Types 1--5]\label{def:types}
Following Zheng et al.~\cite[Sect.~3.1]{ZMI89} and Shen et al.~\cite[Sect.~5.1]{SGW20}, define the first three round permutations by
\[
 R^{(i)}=\rho\circ U_{J_i},\qquad
 J_1=\{1\},\quad J_2=\{1,3,\ldots,d-1\},\quad J_3=\{1,\ldots,d-1\},
\]
where \(d\) is even for Type~2. We use the inverse conventions
\[
 R^{(4)}=(R^{(1)})^{-1},\qquad R^{(5)}=(R^{(3)})^{-1},
\]
up to the public rotations in Hoang and Rogaway~\cite[Fig.~6 and Appendix~D]{HR10}. Each occurrence of an inverse round uses its own independent functions.
\end{definition}

By Lemma~\ref{lem:composition} the accumulated public rotation can be removed from the output. In the resulting \emph{fixed coordinates}, an update \(i\to j\) in round \(t\) of a left-rotating network acts on \(i+t-1\to j+t-1\), starting at \(t=1\). This convention also specifies the order of the elementary updates in the inverse networks.

\begin{lemma}[Grouping of cyclic updates]\label{lem:group}
Write \(E_{i,r}\) for \(r\) rounds of Type~\(i\). Up to fixed rotations at the input and output, the following identities hold in distribution.
\[
 E_{5,r}\ \overset{\mathrm d}{=}\ E_{1,r(d-1)},\qquad
 E_{3,r}\ \overset{\mathrm d}{=}\ E_{4,r(d-1)} .
\]
\end{lemma}
\begin{proof}
In fixed coordinates a Type~3 round whose first position is wire \(j\) updates targets \(j-1,j-2,\ldots,j+1\) in descending cyclic order. The next round starts at target \(j\), continuing this sequence. Reversal gives \(r(d-1)\) ascending updates, each from the preceding wire, as in Type~1. The functions have the same joint law in either order. This proves the first identity, and inversion gives the second. See also Nakaya and Iwata~\cite[Sect.~7]{NI22} for the corresponding grouping of tweakable permutations.
\end{proof}

\subsection{Star networks, single-call networks and reflected matchings}

In fixed coordinates the pivot of round \(t\) is \(b=t-1\bmod d\). We write \(x_{-b}\) for the tuple of coordinates of \(x\) other than \(x_b\), in increasing index order. A fixed reordering of this tuple leaves the distribution of a uniform function on tuples unchanged.

\begin{definition}[Cyclic pivot updates]\label{def:stars}
The source-heavy (SH) and target-heavy (TH) stars use a separate function \(f_j\) for each \(j\ne b\). Their updates and the joint contracting update are
\begin{align*}
 R_b^{\mathrm{SH}}(x)&=x+e_b\sum_{j\ne b} f_j(x_j),&
 R_b^{\mathrm{TH}}(x)&=x+\sum_{j\ne b} e_j f_j(x_b),\\
 R_b^{\mathrm{joint}}(x)&=x+e_b F(x_{-b}),&
 F&\sim\Unif(\Func(V^{d-1},V)).
\end{align*}
Each joint round samples a fresh \(F\). The SM4-like and MARS-like updates use a single function \(f\in\Func(V,V)\) per round,
\begin{align*}
 R_b^{\mathrm{SM4}}(x)&=x+e_b f\Bigl(\sum_{j\ne b}x_j\Bigr),&
 R_b^{\mathrm{MARS}}(x)&=x+\Bigl(\sum_{j\ne b}e_j\Bigr)f(x_b).
\end{align*}
\end{definition}

The star wirings follow Chen et al.~\cite[Appendix~A.2]{Chen26}, with independent random functions in place of their component permutations. The last two maps are the fixed-coordinate versions of the constructions of Sun et al.~\cite[Example~1]{Sun24}. In particular, all targets in \(R_b^{\mathrm{MARS}}\) receive the same function value. The construction called MARS-like in Moriai and Vaudenay~\cite[Sect.~3.2]{MV00} instead uses independent coordinate functions and coincides with \(R_b^{\mathrm{TH}}\).

\begin{definition}[Nyberg's reflected matching]\label{def:nyberg}
For \(d=2m\), a round of the reflected network~\cite{Nyb96,Chen26} is the permutation
\[
 x\longmapsto\rho^{-1}\Bigl(x+\sum_{i=m}^{2m-1}e_{2m-1-i}f_i(x_i)\Bigr).
\]
\end{definition}

\subsection{Round bounds}

\begin{table}[t]
\caption{Sufficient round counts for birthday security under adaptive classical queries on \(d\ge4\) branches. \(F\) and \(S\) denote the PRP and SPRP bounds, respectively. An asterisk indicates even \(d\). Each call has a one-word argument except in the joint contraction, where the argument consists of \(d-1\) words.}\label{tab:rounds}
\centering
\begin{tabular}{@{}lcccc@{}}
\toprule
Network & Calls/round & \(F\) & \(S\) & \((F,S)_{d=4}\)\\
\midrule
Type 1 & \(1\) & \(2d-1\) & \(d(d-1)+2\) & \((7,14)\)\\
Type 2\(^*\) & \(d/2\) & \(d+1\) & \(d+2\) & \((5,6)\)\\
Type 3 & \(d-1\) & \(d+1\) & \(d+1\) & \((5,5)\)\\
Type 4 & \(1\) & \(d(d-1)+1\) & \(d(d-1)+2\) & \((13,14)\)\\
Type 5 & \(d-1\) & \(3\) & \(d+1\) & \((3,5)\)\\
\midrule
Source-heavy star & \(d-1\) & \(d+1\) & \(d+2\) & \((5,6)\)\\
Target-heavy star & \(d-1\) & \(d+1\) & \(2d\) & \((5,8)\)\\
Joint contraction~\cite{GS24} & \(1\) joint & \(d+1\) & \(d+1\) & \((5,5)\)\\
SM4-like\(^*\) & \(1\) & \(2d-1\) & \(2d\) & \((7,8)\)\\
MARS-like\(^*\) & \(1\) & \(2d-1\) & \(2d\) & \((7,8)\)\\
Nyberg reflection\(^*\) & \(d/2\) & \(d+1\) & \(3d/2+1\) & \((5,7)\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Classical round bounds]\label{thm:rounds}
Fix \(d\ge4\). Let \(\mathcal W\) be any network of Table~\ref{tab:rounds} satisfying the indicated parity restriction, and let \(F,S\) be its two round counts. There is a constant \(C_{\mathcal W,d}\) such that, for every \(n\ge1\) and every \(0\le q\le N^d\),
\[
 \max\bigl\{\Adv_{E_{\mathcal W,F}}^{\prp}(q),
            \Adv_{E_{\mathcal W,S}}^{\sprp}(q)\bigr\}
 \le C_{\mathcal W,d}\,\frac{q^2}{N}.
\]
\end{theorem}

\begin{proof}
Proposition~\ref{prop:forward} gives the forward estimates for Types~1--5. Their SPRP estimates follow from Theorems~\ref{thm:type2} and~\ref{thm:type1} and Corollary~\ref{cor:grouped}. Propositions~\ref{prop:stars} and~\ref{prop:reflection} establish the bounds for the stars and the reflected matching. The joint contraction is the specialization of Guo and Song~\cite[Theorem~1]{GS24} described in Section~\ref{sec:stars}. Proposition~\ref{prop:conjugate} and Theorem~\ref{thm:two} give the remaining two rows. In each case \(L\) is fixed by \(\mathcal W,d\) and the indicated number of rounds.
\end{proof}

The theorem gives sufficient round counts for~\eqref{eq:birthday}. For \(d=4\), the forward bound for Type~1 requires seven successive calls. By Lemma~\ref{lem:group}, each Type~5 round comprises three such calls. The first complete Type~5 round boundary at or beyond the seventh call is therefore the end of round three.

\section{Forward pseudorandomness}\label{sec:forward}

We first give a sufficient condition for the PRP security of a fixed sequence of unary calls. It depends on the arguments of the calls and on the coefficients with which their values enter the output. The joint contraction has a tuple-valued argument and is treated separately in Section~\ref{sec:stars}.

\subsection{A rank condition for forward pseudorandomness}

In fixed coordinates, call \(t\) acts on the current state \(v\in V^d\) by
\[
 v\longmapsto v+c_t f_t(a_t v),\qquad
 a_t\in\F_2^{1\times d},\quad c_t\in\F_2^{d\times1},\quad a_t c_t=0 .
\]
The last condition makes the update an involution. Let \(u_t\) denote the argument, also called the address, of \(f_t\), and put \(z_t=f_t(u_t)\). Expanding the state before each call yields
\begin{equation}\label{eq:wiring}
 u_t=a_t x+\sum_{j<t}(a_t c_j)z_j,\qquad
 y=x+\sum_{t=1}^{L}c_t z_t .
\end{equation}
For \(1\le t\le L\) let \(I_t=\{j<t:a_t c_j=1\}\) be the set of earlier calls contributing to \(u_t\).

\begin{definition}[Input forms of a call]\label{def:full}
Define the row space \(H_t\) and the set \(\mathcal I\) of \emph{full} positions by
\[
 H_t=\Span_{\F_2}\{a_t\}+\sum_{j\in I_t}H_j,\qquad
 \mathcal I=\{t:\dim H_t=d\}.
\]
For any basis of \(H_t\), let \(h_t(x)\in V^{\dim H_t}\) be the tuple of its evaluations at \(x\). Write \(C_{\mathrm{full}}\) for the matrix with columns \(c_t\), \(t\in\mathcal I\).
\end{definition}

For fixed functions, \(h_t(x)\) determines \(u_t\). Indeed, it determines \(a_t x\) and all \(h_j(x)\) for \(j\in I_t\), so the assertion follows by induction in~\eqref{eq:wiring}. At a full position the tuple determines \(x\) itself. The actual address \(u_t\) is still a single word, and distinct tuples can yield the same address.

\begin{lemma}[Forward rank bound]\label{lem:forward}
Let \(E\) be the permutation defined by~\eqref{eq:wiring} with independent uniform functions \(f_t\colon V\to V\). If \(\rank_{\F_2} C_{\mathrm{full}}=d\), then
\[
 \Adv_E^{\prp}(q)\le \left(\frac{L}{N}+\frac{1}{N^d}\right)\binom q2 .
\]
\end{lemma}
\begin{proof}
For each \(t\), sample an independent uniform function \(T_t\colon V^{\dim H_t}\to V\). Consider the auxiliary experiment
\begin{align*}
 Z_t(x)&=T_t(h_t(x)), &
 \widehat u_t(x)&=a_t x+\sum_{j\in I_t} Z_j(x),\\
 \widehat E(x)&=x+\sum_{t=1}^{L}c_t Z_t(x).
\end{align*}
Condition on all \(T_t\) with \(t\notin\mathcal I\). For distinct inputs \(x\), the vectors \((Z_t(x))_{t\in\mathcal I}\) are independent and uniform on \(V^{|\mathcal I|}\). Multiplication by \(C_{\mathrm{full}}\) maps each such vector uniformly onto \(V^d\) by the rank assumption. Thus \(\widehat E\) is a uniform random function even under this conditioning. In particular, its adaptive transcript is independent of the tables at nonfull positions.

We couple the two evaluations by assigning the same uniform word to a new tuple and a new address at position \(t\). Equal tuples imply equal auxiliary addresses by construction. Hence, for distinct query inputs \(x_1,\ldots,x_q\), the first discrepancy requires an event
\[
 \mathcal B_{i,k,t}=
 \{h_t(x_i)\ne h_t(x_k),\ \widehat u_t(x_i)=\widehat u_t(x_k)\},
 \qquad i<k .
\]
We bound its probability in the auxiliary experiment.

If \(I_t\cap\mathcal I\ne\varnothing\), fix \(j\) in the intersection. Conditional on the preceding evaluations, the current input \(x_k\), the nonfull tables and all other full returns at \(x_k\), the word \(Z_j(x_k)\) remains uniform. It enters \(\widehat u_t(x_k)\) with coefficient one. Therefore \(\Pr[\mathcal B_{i,k,t}]\le1/N\).

If \(I_t\cap\mathcal I=\varnothing\), condition on the entire external transcript. The tables contributing to \(\widehat u_t\) retain their independent uniform laws. If \(h_j(x_i)\ne h_j(x_k)\) for some \(j\in I_t\), the difference \(Z_j(x_i)+Z_j(x_k)\) is uniform independently of all other contributing tables. Otherwise, unequal tuples at \(t\) imply \(a_t x_i\ne a_t x_k\), in which case the two addresses differ. The same probability bound follows.

Summing over the \(L\binom q2\) choices of \(i,k,t\) gives the first term. Coupling independent uniform replies with sampling without replacement on \(V^d\) adds at most \(\binom q2/N^d\).
\end{proof}

\begin{corollary}[Coordinate updates]\label{cor:marks}
For updates \(i\to j\), initialize \(D_j=\{j\}\) on each wire \(j\). At an update \(i\to j\), mark \(j\) if \(D_i\) contains all \(d\) indices, and replace \(D_j\) by \(D_j\cup D_i\). Marks are permanent. If all wires are marked at the output, Lemma~\ref{lem:forward} applies.
\end{corollary}
\begin{proof}
Before an update from \(i\), the coordinate rows indexed by \(D_i\) span its space \(H_t\), by induction on the updates. A mark at \(j\) thus contributes the column \(e_j\) to \(C_{\mathrm{full}}\).
\end{proof}

\subsection{Application to the five cyclic networks}

\begin{proposition}[PRP bounds for Types 1--5]\label{prop:forward}
In the order of Definition~\ref{def:types}, the following round counts suffice for the bound of Lemma~\ref{lem:forward}.
\[
 (F_1,F_2,F_3,F_4,F_5)=(2d-1,\ d+1,\ d+1,\ d(d-1)+1,\ 3).
\]
\end{proposition}
\begin{proof}
For Types~1 and~4, consider the schedule \(t-k\to t\bmod d\) at times \(t\ge1\), where \(\gcd(k,d)=1\). The successive preceding updates contributing to the source occur at \(t-k,t-2k,\ldots\). At \(t=1+(d-1)k\), the first \(d-1\) such times are positive and the indices \(t-k,\ldots,t-dk\), in steps of \(k\), cover all residues modulo \(d\). This update and the next \(d-1\) updates mark every target. The lag \(k\) equals 1 for Type~1 and \(d-1\) for Type~4 after numbering the wires in reverse target order. The corresponding counts are \(d+(d-1)k\).

In Type~2 the target parity alternates. After layer \(j\le d-1\), the set on each updated wire consists of \(j+1\) consecutive indices ending at that wire. This holds at \(j=1\), and at each subsequent layer the source contributes the preceding \(j\) indices. Layers \(d,d+1\) therefore mark the two parities.

Finally, Lemma~\ref{lem:group} and the permanence of marks give
\[
 F_3=\left\lceil\frac{F_4}{d-1}\right\rceil=d+1,\qquad
 F_5=\left\lceil\frac{F_1}{d-1}\right\rceil=3 .
\]
The conclusion follows from Corollary~\ref{cor:marks}.
\end{proof}

\section{Transcript interpolation for strong pseudorandomness}\label{sec:mass}

For an inverse query, the adversary specifies the output \(y\) of~\eqref{eq:wiring}. Consequently the returns in that evaluation satisfy a prescribed linear constraint. A transcript imposes one such constraint per row, together with equalities arising from repeated evaluations of the same table entry. We first give a sufficient condition for a lower bound on the probability of a fixed transcript. We then apply the bound to adaptive queries in either direction.

\subsection{Transcripts and extension of the word space}

Fix the coins of an adversary. After eliminating queries determined by previous answers and appending unused queries if necessary, we may assume that the adversary obtains exactly \(q\) pairs. A transcript is a sequence
\[
 \tau=((b_e,x_e,y_e))_{e=1}^q,\qquad
 b_e\in\{+,-\},\quad x_e,y_e\in V^d .
\]
For \(b_e=+\) the adversary specifies \(x_e\) and receives \(y_e\). For \(b_e=-\) it specifies \(y_e\) and receives \(x_e\). In either case the constraint is \(E(x_e)=y_e\). We call a transcript \emph{legal} if the \(x_e\)'s are pairwise distinct and the \(y_e\)'s are pairwise distinct. We consider only transcripts compatible with the adversary's choices.

Let \(\mathsf{Ind}\) answer each query by an independent uniform element of \(V^d\), terminating with failure if the new pair violates legality. For a legal transcript \(\tau\), the probabilities under \(\mathsf{Ind}\) and under a uniform permutation are
\begin{equation}\label{eq:leaf}
 p_{\mathsf{Ind}}(\tau)=N^{-dq},\qquad
 p_{\Pi}(\tau)=\frac{1}{(N^d)_q},\qquad
 (M)_q=\prod_{i=0}^{q-1}(M-i).
\end{equation}
Indeed, after \(i\) pairs a uniform permutation has \(N^d-i\) equiprobable replies to a query in either direction.

\begin{definition}[Transcript witness]\label{def:witness}
A witness for a legal transcript \(\tau\) consists of a finite-dimensional binary vector space \(\widetilde V\supseteq V\) and words \(z_{t,e}\in\widetilde V\) for all positions \(t\) and rows \(e\). They satisfy the endpoint equations and the table-consistency condition
\begin{align}
 y_e&=x_e+\sum_{t=1}^L c_t z_{t,e},&
 u_{t,e}&=a_t x_e+\sum_{j\in I_t} z_{j,e},\label{eq:rows}\\
 u_{t,e}=u_{t,e'}&\ \Longrightarrow\ z_{t,e}=z_{t,e'}
 &&\text{for all }t,e,e'.\label{eq:consistency}
\end{align}
\end{definition}

In constructing a witness, we call a new basis vector in a complement of \(V\) a \emph{tag}. Different tags are linearly independent modulo \(V\). In particular, for \(v,v'\in V\) and tags \(\alpha,\alpha'\), equality \(v+\alpha=v'+\alpha'\) implies both \(v=v'\) and \(\alpha=\alpha'\). The extension is used only in Definition~\ref{def:witness}. All probabilities below refer to functions on the original \(n\)-bit word space.

\subsection{Probability of a witnessed transcript}

Let \(K\) count the positions whose address can vary when the endpoints in~\eqref{eq:rows} are fixed and the returns range over solutions of the linear equations. This property depends only on the homogeneous system. In particular \(K\le L\), and the first and last positions of a sequence of distinct calls have endpoint-determined addresses.

\begin{lemma}[Interpolation bound]\label{lem:mass}
For a legal transcript \(\tau\) admitting a witness, the probability \(p_E(\tau)\) in the real experiment satisfies
\begin{equation}\label{eq:mass}
 p_E(\tau)\ge N^{-dq}(1-K\epsq).
\end{equation}
If every adversary obtains a legal transcript admitting a witness in \(\mathsf{Ind}\) with probability at least \(1-\delta\), then
\[
 \Adv_E^{\sprp}(q)\le\delta+K\epsq .
\]
\end{lemma}
\begin{proof}
Start with a distinct return variable \(z_{t,e}\) at every position and row, subject to the \(dq\) endpoint equations. If two addresses at a common position agree identically on the affine solution space, identify the corresponding return variables. Repeat until every such pair has a common variable. Each identification reduces the number of variables. Since the coefficients are binary, elimination gives the same forced equalities over \(\widetilde V\). The witness therefore satisfies every identification by~\eqref{eq:consistency}. Projecting the witness onto \(V\) preserves the linear equations, so the system remains consistent.

Suppose \(g\) variables remain and the final system has rank \(k\le dq\) over \(\F_2\). It has \(N^{g-k}\) solutions in \(V\). For two different variables at the same position, the difference of their addresses is either a nonzero constant or a nonconstant affine form in the free words. Under the uniform distribution on solutions, a nonconstant form vanishes with probability \(1/N\). Only the \(K\) positions with variable addresses can contribute to this event. A union bound leaves at least \(N^{g-dq}(1-K\epsq)\) solutions in which different variables at a common position have distinct addresses.

Each such solution prescribes exactly \(g\) distinct function entries. Its probability is \(N^{-g}\) by independence. Two distinct solutions give disjoint events, since evaluating the network on the prescribed inputs recovers all return variables. This proves~\eqref{eq:mass}.

Let \(\mathcal G\) be the set of legal transcripts with a witness. We may assume \(K\epsq<1\). By~\eqref{eq:leaf} and~\eqref{eq:mass},
\[
 \sum_{\tau\in\mathcal G}\min\{p_E(\tau),p_\Pi(\tau)\}
 \ge (1-K\epsq)\Pr_{\mathsf{Ind}}[\mathcal G]
 \ge 1-\delta-K\epsq .
\]
The total variation distance of the transcript distributions is one minus their total overlap. The claimed bound follows by averaging over the adversary's coins and taking the supremum.
\end{proof}

\subsection{Interpolation on bipartite graphs}\label{sec:forest}

Write \([q]=\{1,\ldots,q\}\). A \emph{row key} is a map \(a\colon[q]\to\mathcal A\) into a finite set. We say that \(a\) determines \(b\) if \(a(e)=a(e')\) implies \(b(e)=b(e')\). Given two keys \(a,b\), write \((a,b)\) for the bipartite multigraph with vertex sets given by disjoint copies of their images and one edge \((a(e),b(e))\) per row \(e\). A pair of parallel edges forms a cycle. Refining a key amounts to splitting its vertices.

Several applications of Lemma~\ref{lem:mass} require a pair of masks \(P,Q\) whose values depend on the respective keys and satisfy
\begin{equation}\label{eq:forest}
 P_{a(e)}+Q_{b(e)}=\lambda_e\qquad(e\in[q]).
\end{equation}
The labels \(\lambda_e\) are prescribed words in the extension space.

\begin{lemma}[Forest equations]\label{lem:forest}
If \((a,b)\) is a forest, then~\eqref{eq:forest} admits a solution for arbitrary labels, with one free mask per component. Within a component, the difference of two masks equals the sum of the labels on the unique path between their vertices. Choosing independent root tags modulo the span of the labels separates the masks of distinct components modulo that span.
\end{lemma}
\begin{proof}
Fix one root mask per tree and solve each edge equation in order of increasing distance from the root. Each nonroot mask is determined once. Summing along a path cancels the internal masks, proving the difference formula. Every mask is the sum of its root mask and a linear combination of edge labels.
\end{proof}

\begin{lemma}[Freshness and refinement]\label{lem:fresh}
On each endpoint space fix at most \(b\) word-valued linear maps
\[
 \lambda_{\alpha}\colon V^d\to V,\qquad
 \lambda_{\alpha}(x)=\sum_{i=0}^{d-1}\alpha_i x_i,
 \qquad 0\ne\alpha\in\F_2^d .
\] Call a form \emph{fresh} on a reply if its value differs from its values on all preceding endpoints on the same side. In \(\mathsf{Ind}\) the probability that some prescribed reply form fails to be fresh is at most \(b\epsq\). If all tests pass, each graph formed by one prescribed input form and one prescribed output form is a forest, as is every refinement of such a graph.
\end{lemma}
\begin{proof}
Fix an index \(i\) with \(\alpha_i=1\). Conditional on the preceding pairs, the chosen query and all other reply words, the \(i\)-th reply word is uniform on \(V\). The form \(\lambda_\alpha\) is its translate and is therefore uniform on \(V\). Summing \(b(e-1)/N\) over the rows gives the bound. Each new edge has a new vertex on the reply side, so it cannot create a cycle. Splitting vertices preserves this property.
\end{proof}

More generally, any graph map to a forest that is injective on edges incident at each vertex embeds every connected component as a subtree. A path without immediate reversal maps to a path without immediate reversal, and such a path cannot revisit a vertex in a forest.

\section{Cyclic stars and reflected matchings}\label{sec:stars}

The constructions of Definition~\ref{def:stars} differ in the joint distribution of their function values. In the TH network the tuple \((f_j(v))_{j\ne b}\) is uniform in \(V^{d-1}\) for each \(v\), independently across distinct \(v\). Thus the entire tuple of functions has the law of a uniform function \(V\to V^{d-1}\). In the SH network, by contrast, the function of \(d-1\) arguments is constrained to be a sum of unary functions.

\paragraph{Joint contraction.}
For the joint update, specialize the quasi-Feistel construction of Guo and Song~\cite[Theorem~1]{GS24} to the XOR combiner and identity input and output permutations. Removing the accumulated rotation identifies its successive targets with the cyclic pivots \(b=0,1,\ldots,d-1,0,\ldots\). For \(d\ge3\) and \(r=d+1\), their theorem gives
\[
 \Adv_{E_{\mathrm{joint},r}}^{\prp}(q)
 \le \Adv_{E_{\mathrm{joint},r}}^{\sprp}(q)
 \le \frac{dq^2}{N}+\frac{q^2}{N^d}.
\]
The first inequality follows by restricting the two-sided experiment to forward queries. The proof for the SH network below accounts for its additive form.

\subsection{Interpolation at selected updates}

Consider a factorization \(E=E_3\circ E_2\circ E_1\) into consecutive segments of coordinate updates. For each transcript row, evaluate \(E_1\) on \(x\) and \(E_3^{-1}\) on \(y\) in the extension space of Definition~\ref{def:witness}, assigning a distinct tag to each distinct pair of position and argument. Write \(l=E_1(x)\) and \(r'=E_3^{-1}(y)\) for the two resulting boundary states.

In this evaluation a target word after an update determines both its preceding value and the source word. Indeed, the component in the span of the tags of the current position identifies the argument, and subtracting that tag recovers the preceding value. Induction on the updates shows that the word on wire \(j\) determines the endpoint coordinates indexed by its set \(D_j\) in Corollary~\ref{cor:marks}. For evaluation from the output, the analogous assertion uses the reversed sequence of updates.

\begin{lemma}[Interpolation at a cut]\label{lem:join}
Suppose \(E_2\) contains a selection of exactly one update to each target. For every selected update \(i\to j\) suppose that one of the following holds.
\begin{enumerate}
\item The selected update to \(i\) occurs later and \(l_i\) determines \(x\).
\item The selected update to \(i\) occurs earlier and \(r'_i\) determines \(y\).
\end{enumerate}
Then every legal transcript satisfying these conditions admits a witness.
\end{lemma}
\begin{proof}
In the witness prescribe the value \(l_j+r'_j\) at the selected update to \(j\) and zero at all other updates to \(j\) in \(E_2\). Thus wire \(j\) carries \(l_j\) before its selected update and \(r'_j\) afterwards. By hypothesis the argument of every selected call determines one endpoint of its row, hence separates the rows of a legal transcript. Arbitrary prescribed values at this call are therefore consistent. All other calls in \(E_2\) satisfy~\eqref{eq:consistency} by the constant assignment. These assignments join \(l\) to \(r'\) in every row.
\end{proof}

\begin{proposition}[Cyclic stars]\label{prop:stars}
Let \(E_{\mathrm{SH},r}\) and \(E_{\mathrm{TH},r}\) denote the cyclic stars of Definition~\ref{def:stars}. Both satisfy Lemma~\ref{lem:forward} at \(r=d+1\). For \((\mathcal W,r)\in\{(\mathrm{SH},d+2),(\mathrm{TH},2d)\}\),
\[
 \Adv_{E_{\mathcal W,r}}^{\sprp}(q)
 \le \bigl(r(d-1)+N^{1-d}\bigr)\epsq .
\]
\end{proposition}
\begin{proof}
For the forward SH bound, after the first round \(D_0\) contains all indices. The calls from wire 0 mark targets \(1,\ldots,d-1\) in succession. Each of these wires then has the full index set, so the next update to 0 marks the last target. In the TH network, pivot \(d-1\) has received a contribution from each earlier pivot before it is used as a source. It therefore marks all other targets in round \(d\). Pivot 0 marks \(d-1\) in round \(d+1\). Both assertions follow from Corollary~\ref{cor:marks}.

For the SH two-sided bound take \(E_1,E_3\) to consist of the first and last rounds, respectively. Their pivots are 0 and 1. Thus \(l_0\) determines \(x\) and \(r'_1\) determines \(y\). The middle pivots are \(1,\ldots,d-1,0\). Select the updates \(0\to j\) at pivots \(j=1,\ldots,d-1\) and \(1\to0\) at the final middle pivot. The former satisfy the first condition of Lemma~\ref{lem:join} and the latter satisfies the second.

For the TH two-sided bound take \(d-1\) rounds at each end. The two middle pivots are \(d-1\) and 0. The forward dependency calculation and its reversal show that \(l_{d-1}\) determines \(x\) and \(r'_0\) determines \(y\). Select all updates from \(d-1\) in the first middle round and \(0\to d-1\) in the second. Lemma~\ref{lem:join} again applies.

In either case every legal transcript has a witness. The probability of an illegal reply in \(\mathsf{Ind}\) is at most \(\binom q2/N^d\). Substitution in Lemma~\ref{lem:mass} with \(K\le L=r(d-1)\) proves the result.
\end{proof}

\subsection{Nyberg's reflected matching}

For this calculation index the layers of Definition~\ref{def:nyberg} from \(t=0\). Wire \(u\) occupies physical position \(u+t\bmod 2m\). Whenever it is a source, its target in fixed coordinates is \(-1-2t-u\bmod 2m\).

\begin{proposition}[Reflected matching]\label{prop:reflection}
Let \(d=2m\ge4\). The \(2m+1\)-round reflected network satisfies Lemma~\ref{lem:forward}. Its \(3m+1\)-round SPRP advantage is at most \(\bigl(m(3m+1)+N^{1-d}\bigr)\epsq\).
\end{proposition}
\begin{proof}
In layers \(0,\ldots,m-1\), wire 0 receives every odd source. The final such source, wire 1, received wire \(2j\) in layer \(m-1-j\) for each \(1\le j<m\). Hence \(D_0\) contains all \(2m\) indices. At \(t=m+j\) the update rule yields
\[
 \begin{array}{lll}
 0\to -1-2j & (0\le j<m), &\text{odd targets},\\
 -1\to -2j & (1\le j\le m), &\text{even targets}.
 \end{array}
\]
The update \(0\to-1\) at \(t=m\) makes \(D_{-1}\) full. By layer \(2m\) both parities are marked, establishing the forward bound.

For \(3m+1\) layers take \(m\) layers at each end. Reversing the layer order and relabelling the physical positions by \(i\mapsto m-1-i\bmod 2m\) preserves both halves and their pairing, and reverses the shift. In layer \(3m\) this relabelling maps the position of wire \(-1\) to 0. Thus \(r'_{-1}\) determines \(y\), just as \(l_0\) determines \(x\). Select the two displayed families of updates. Every odd target reads \(l_0\) before the selected update to 0, and every even target reads \(r'_{-1}\) after the selected update to \(-1\). Lemmas~\ref{lem:join} and~\ref{lem:mass} give the stated bound with \(L=m(3m+1)\).
\end{proof}

\section{SM4-like and MARS-like networks}\label{sec:sweeps}

For the two single-call constructions in Definition~\ref{def:stars}, the linear form specifying the argument of one construction is the transpose of the update column of the other. At even width the same invertible linear map exchanges these two vectors at every position.

\begin{proposition}[Linear conjugacy]\label{prop:conjugate}
Let \(d\) be even, \(\mathbf1\in\F_2^d\) the all-ones column, and \(H=I+\mathbf1\mathbf1^\top\). For every \(r\) and every fixed sequence of functions, the networks in fixed coordinates satisfy
\[
 E_{\mathrm{MARS},r}=H\circ E_{\mathrm{SM4},r}\circ H^{-1}.
\]
Consequently their PRP and SPRP advantages agree for every \(q\). Both networks satisfy the forward rank bound at \(r=2d-1\).
\end{proposition}
\begin{proof}
Writing \(J=\mathbf1\mathbf1^\top\), we have \(J^2=dJ=0\), hence \(H^2=I\). The matrix \(H\) commutes with \(\rho\). For pivot \(i\), conjugating the SM4-like update gives
\[
 H\bigl(Hx+e_i f(e_i^\top H Hx)\bigr)
 =x+He_i f(e_i^\top x)=R_i^{\mathrm{MARS}}(x).
\]
Composition and Lemma~\ref{lem:composition} prove the equality of advantages.

For the SM4-like network the address rows are \(e_i^\top H\) and the update columns are \(e_i\), in cyclic order. Consecutive targets differ, so \(t-1\in I_t\) for \(t>1\). Hence \(H_t\) contains the span of the first \(t\) address rows. The first \(d\) rows form the invertible matrix \(H\), so positions \(d,\ldots,2d-1\) are full and their columns form a basis. Lemma~\ref{lem:forward} gives the result.
\end{proof}

\subsection{Interpolation over two consecutive passes}

\begin{theorem}[SPRP security of the single-call networks]\label{thm:two}
For even \(d\ge4\) and \(\mathcal W\in\{\mathrm{SM4},\mathrm{MARS}\}\),
\[
 \Adv_{E_{\mathcal W,2d}}^{\sprp}(q)\le (2d-1)\epsq.
\]
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:conjugate} it suffices to treat the SM4-like network. Each of the two passes updates wires \(0,\ldots,d-1\) in order. For a transcript row \((x,y)\), define
\[
 s=Hx,\qquad t=Hy,\qquad
 U_i=(s_0,\ldots,s_i),\qquad W_i=(t_i,\ldots,t_{d-1}).
\]
We first assign the two function values at target \(i\) as functions of \(U_i\) and \(W_i\), respectively. We then verify that the actual one-word addresses determine these tuples.

\paragraph{The intermediate state.}
By Lemma~\ref{lem:fresh}, except with probability at most \(\epsq\), the coordinate \(s_0\) is fresh on every inverse reply and \(t_{d-1}\) is fresh on every forward reply. This implies legality and makes \(B=(s_0,t_{d-1})\) a forest. For each \(i\), \(G_i=(U_i,W_i)\) refines \(B\). By Lemma~\ref{lem:forest} the equations
\[
 P_i(U_i)+Q_i(W_i)=x_i+y_i
\]
admit solutions with independent root tags across all trees and positions. Thus \(x_i+P_i(U_i)=y_i+Q_i(W_i)\) is a common intermediate word. Each mask differs from its root tag by an element of \(V\).

\paragraph{Consistency at the actual addresses.}
The first-pass address at \(i\), computed from the left, and the second-pass address, computed from the right, are
\begin{equation}\label{eq:two}
 A_i=s_i+\sum_{j<i}P_j(U_j),\qquad
 B_i=t_i+\sum_{j>i}Q_j(W_j).
\end{equation}
Every earlier first-pass return affects the first sum, since it was written to another wire. Undoing the later second-pass writes gives the other sum.

Suppose two rows have the same \(A_i\). For \(i=0\) they agree on \(U_0\). For \(i>0\) compare root tags in~\eqref{eq:two}. The two edges belong to the same tree of \(G_j\) for each \(j<i\). In \(G_0\) the right key \(W_0=Hy\) is injective, so the rows have the same \(s_0\). Each component of \(G_j\) embeds in \(B\) since row edges in \(B\) are distinct. Thus the common \(s_0\) identifies a unique left vertex \(U_j\) in that component. Cancelling the now equal first-pass returns leaves equal \(s_i\). This proves equality of \(U_i\).

For the reverse direction, equality of \(B_i\) gives membership in the same trees for \(j>i\). If \(i=d-1\) the address is \(t_{d-1}\) itself. Otherwise \(U_{d-1}=Hx\) is injective, so the tree of \(G_{d-1}\) fixes \(t_{d-1}\). Embedding now identifies all \(W_j\) for \(j>i\), and cancellation gives equal \(t_i\). Thus \(B_i\) determines \(W_i\).

The assigned returns therefore satisfy~\eqref{eq:consistency}. Together with the common intermediate state they give a witness. The first and last addresses are fixed by the endpoints, so Lemma~\ref{lem:mass} gives \(\epsq+(2d-2)\epsq\).
\end{proof}

\section{Strong pseudorandomness of Type~2}\label{sec:t2}

\begin{theorem}[Type~2]\label{thm:type2}
Let \(d=2m\ge4\) and \(r=d+2\). For the Type~2 network of Definition~\ref{def:types},
\[
 \Adv_{E_{2,r}}^{\sprp}(q)\le mr\epsq .
\]
\end{theorem}

In fixed coordinates Type~2 alternates between matchings with odd and even targets. We reserve two layers at each end and assign a distinct tag to each distinct table entry in the remaining \(d-2\) layers. The two outer layers at either end then impose consistency conditions on the boundary words. We express these conditions as acyclicity of bipartite graphs. The essential step is that an even set of edges in such a graph imposes even multiplicities on progressively longer tuples of endpoint coordinates. Each additional update extends the tuple by two coordinates.

\subsection{Boundary equations}

Put \(u=m-1\). Each wire receives \(u\) updates in the middle \(d-2\) layers. We index them from the input for odd wires and from the output for even wires. For a row with endpoints \(x,y\), put
\[
 z^{(j)}=\begin{cases}x&j\text{ odd},\\y&j\text{ even},\end{cases}
 \qquad i_j=z^{(j)}_{j-1},\qquad B_j=(i_j,z^{(j)}_j).
\]
Write \(r_j\) for the boundary word on wire \(j\) adjacent to \(z^{(j)}\) and \(\ell_j\) for the boundary word at the opposite end of the middle segment. We seek masks \(C_j,P_j\) satisfying
\begin{equation}\label{eq:boundaries}
 r_j=z^{(j)}_j+C_j(i_j),\qquad
 \ell_j=z^{(j-1)}_j+P_j(B_{j-1}).
\end{equation}
The first equality assigns each return \(C_j(i_j)\) to its actual argument \(i_j\). In the second equality we provisionally index the returns by the pair \(B_{j-1}\). The network evaluates this function at the single word \(r_{j-1}\). To satisfy~\eqref{eq:consistency} it therefore suffices to prove, for every \(j\) and all rows \(e,e'\), that
\begin{equation}\label{eq:recover}
 r_j(e)=r_j(e')\quad\Longrightarrow\quad B_j(e)=B_j(e').
\end{equation}

Let \(h_{j,0}=r_j\) and denote the argument and updated word of the \(k\)-th middle update to \(j\) by \(X_{j,k}\) and \(h_{j,k}\), respectively. By alternation,
\[
 X_{j,1}=\ell_{j-1},\qquad h_{j,u}=\ell_j .
\]
At \(d=4\) there is one middle update per wire, with argument \(\ell_{j-1}\) and target changing from \(r_j\) to \(\ell_j\). For general \(d\), let \(\tau_{j,k}\) assign one tag per distinct argument at this position. Equating the two expressions for the boundary values gives
\[
 C_j(i_j)+P_j(B_{j-1})
   =z^{(j)}_j+z^{(j-1)}_j+\sum_{k=1}^{u}\tau_{j,k}(X_{j,k}).
\]
Thus the vertices of \(G_j=(i_j,B_{j-1})\) index the two families of unknown masks. The middle tags on the right depend on the boundary assignments. We construct the masks and the tags together, one transcript row at a time.

\paragraph{Assignment of boundary masks.}
Process the rows in order. For a forward query the chosen input specifies the keys of \(C_j\) for odd \(j\) and of \(P_j\) for even \(j\). For an inverse query the two parities are interchanged. Each previously assigned key retains its mask. Each new key on the chosen side receives an independent root tag. Equation~\eqref{eq:boundaries} then fixes the boundary on that side. Evaluation of the middle layers with the tag maps fixes the opposite boundary before the reply is sampled. The reply and~\eqref{eq:boundaries} determine the remaining masks.

\paragraph{Exceptional probability.}
Require freshness of the \(m\) odd output coordinates on forward replies and of the \(m\) even input coordinates on inverse replies. These are precisely the reply coordinates of the form \(z^{(j-1)}_j\). Every reply-side key of either mask family contains one of the tested coordinates. Thus the new assignments concern previously unused keys, and each \(G_j\) acquires a leaf or an isolated edge. Each component has one root tag.

Let \(\pi\) be the projection retaining \(V\) and the root tags and annihilating all middle tags. The word \(\pi h_{j,k}\) is independent of \(k\) and identifies its \(G_j\) component modulo \(V\). In addition to freshness require injectivity of \(\pi P_j\) on its keys. A new mask on the chosen side has an independent root tag. On the reply side,
\[
 \pi P_j(B_{j-1})=\pi\ell_j+z^{(j-1)}_j,
\]
where \(\ell_j\) is fixed before the reply. For each earlier row, freshness and injectivity exclude at most two values of each tested coordinate. The total exceptional probability is at most \(2m\epsq\). Outside this event all rows are legal.

\subsection{Parity constraints on tagged updates}

It remains to establish~\eqref{eq:recover}. If the masks \(C_j(i_j)\) are distinct modulo \(V\) for distinct \(i_j\), then \(r_j\) determines \(i_j\), and~\eqref{eq:boundaries} recovers the second coordinate of \(B_j\). The following lemma reduces this separation property to acyclicity of a graph on the adjacent wire.

For a row key \(a\) and \(S\subseteq[q]\), define \(\partial_a S\in\F_2^{\operatorname{im}a}\) by
\[
 (\partial_a S)_v=\bigl|\{e\in S:a(e)=v\}\bigr|\bmod 2 .
\]
We call \(S\) \emph{even on \(a\)} if \(\partial_a S=0\). If \(a\) determines \(b\), then \(\partial_a S=0\) implies \(\partial_b S=0\) by summing over the fibers of \(b\). A graph \((a,b)\) is a forest if and only if
\[
 \partial_a S=\partial_b S=0\ \Longrightarrow\ S=\varnothing .
\]
Indeed, a cycle is even on both keys, whereas every nonempty subforest has a leaf.

\begin{lemma}[Parity along a sequence of updates]\label{lem:tag}
Let \(G=(a,b)\) be a tree on a set of rows. Suppose that on each row the words \(h_0,\ldots,h_u\), \(u\ge1\), satisfy
\begin{align*}
 h_0&=v+C(a),\qquad h_u=w+P(b),\\
 h_k&=h_{k-1}+\tau_k(X_k)\qquad(1\le k\le u).
\end{align*}
Here \(v,w\in V\) and the keys \(X_k\) may depend on the row. The tags belonging to distinct pairs \((k,X_k)\) are independent modulo \(V\). If \(H=(b,X_1)\) is a forest, then
\begin{enumerate}
\item \(C(a)\) and \(C(a')\) are distinct modulo \(V\) for \(a\ne a'\).
\item Let \(S\) be a subset of the rows of \(G\). For \(1\le k\le u\), suppose \(\partial_{h_0}S=\partial_{h_k}S=0\). For each component of \(H\), the restriction \(T\) of \(S\) to its edges satisfies
\[
 \partial_a T=\partial_{X_1}T=\cdots=\partial_{X_k}T=0 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Along a path between distinct left vertices of \(G\), add the equations \(C(a)+P(b)=v+w+\sum_j\tau_j(X_j)\). If the two end masks agree modulo \(V\), all tag counts are even. The path is also even on \(b\), contradicting the forest property of \(H\).

For the second part let \(S\) be the given set. Pair its rows at equal \(h_k\). For each pair take the path in \(G\) joining its two \(b\)-vertices, possibly an empty path. The sum of all write tags on that path equals the difference of the two \(P\)-masks modulo \(V\). Since the paired \(h_k\)'s coincide, this difference uses only tags after \(k\). The path is thus even on \(X_1,\ldots,X_k\) and on its internal left vertices. Viewed in \(H\), it has only the two prescribed \(b\)-ends of odd degree. It must be the unique path between them, since the symmetric difference of two choices would be even at every vertex.

The symmetric difference of these paths has the same odd \(b\)-vertices as \(S\). Both it and \(S\) are even on \(X_1\), the latter by summing \(h_0+h_k\) on \(S\). Uniqueness in \(H\) therefore makes the symmetric difference equal to \(S\). Each path lies in one component of \(H\), giving the required parities there.
\end{proof}

\subsection{Recovery of the boundary keys}

For \(0\le k\le u\), let \(D_{j,k}=(B_j,h_{j,k})\). On a tree \(U\) of \(G_j\), the substitution in Lemma~\ref{lem:tag} is
\[
 \begin{aligned}
 a&=i_j,& b&=B_{j-1},& (v,w)&=(z^{(j)}_j,z^{(j-1)}_j),\\
 C&=C_j,& P&=P_j,& (h_k,X_k)&=(h_{j,k},X_{j,k})\quad(k\ge1).
 \end{aligned}
\]
Here \(h_0=r_j\) and \(\tau_k=\tau_{j,k}\). Since \(X_{j,1}=\ell_{j-1}=h_{j-1,u}\), the graph \(H\) in the lemma is the restriction of \(D_{j-1,u}\) to the rows of \(U\). Part~1 gives the required separation once \(D_{j-1,u}\) is a forest. We use Part~2 to prove this forest property by induction.

\begin{lemma}[Acyclicity of the boundary graphs]\label{lem:windows}
For a transcript satisfying the freshness and injectivity conditions above, \(D_{j,u}\) is a forest for every \(j\).
\end{lemma}
\begin{proof}
We proceed by induction on the number of rows, starting with the empty graph. For all \(j\) such that \(z^{(j)}\) is the latest reply, the key \(B_j\) is new. Hence the new edge preserves acyclicity for this parity. For \(j\) of the other parity, the neighboring graph \(D_{j-1,u}=(B_{j-1},X_{j,1})\) is therefore a forest, as is its restriction \(H\) to any tree of \(G_j\).

For the latter parity let \(Z_{j,t}\) denote the \(t\) consecutive words of \(z^{(j)}\) ending at \(j\), cyclically. We prove by induction on \(k\), simultaneously for all such \(j\), that
\begin{equation}\label{eq:window}
 \partial_{B_j}S=\partial_{h_{j,k}}S=0
 \quad\Longrightarrow\quad\partial_{Z_{j,2k+2}}S=0
 \qquad(1\le k\le u).
\end{equation}
Restrict \(S\) to each component of \(D_{j,k}\). Both parities on the left of~\eqref{eq:window} persist under this restriction. On one such component the projection \(\pi h_{j,k}\) is constant, since both vertex keys determine it. The component lies in one \(G_j\) tree. Also \(B_j\) determines \(h_{j,0}\). Apply Part~2 of Lemma~\ref{lem:tag} on this tree. The restricted set splits further into parts \(T\), one per component of the restricted graph \(H\), each even on \(i_j,X_{j,1},\ldots,X_{j,k}\).

On each part the value
\[
 \pi X_{j,1}=i_j+\pi P_{j-1}(B_{j-2})
\]
is constant. Indeed both \(X_{j,1}\) and \(B_{j-1}\) determine it, the latter through \(r_{j-1}\). By injectivity, \(i_j\) and \(B_{j-2}\) determine one another on \(T\). For \(k=1\), evenness on \(i_j\) now implies evenness on the three-word tuple \((B_{j-2},i_j)\). For \(k>1\), between successive reads of wire \(j-1\) there is a single write to it from wire \(j-2\). Thus
\[
 X_{j,k-1}+X_{j,k}=\tau(h_{j-2,k-1})
\]
for that position's tag map. Summing over \(T\) gives evenness on \(h_{j-2,k-1}\). Together with evenness on \(B_{j-2}\), induction gives evenness on \(Z_{j-2,2k}\). Its last pair determines \(i_j\) on \(T\).

In both cases \(T\) is even on the \(2k+1\) words ending at \(j-1\). Recombine the parts in the original component. There \(z^{(j)}_j=\pi h_{j,k}+\pi C_j(i_j)\) is determined by \(i_j\), so adjoining it proves~\eqref{eq:window}. At \(k=u\) the length is \(2u+2=d\). Distinct endpoints force every even set to be empty.
\end{proof}

\begin{proof}[Theorem~\ref{thm:type2}]
For each component of \(G_j\), Lemma~\ref{lem:windows} supplies the auxiliary forest \(D_{j-1,u}\) required in Lemma~\ref{lem:tag}. Consequently distinct keys \(i_j\) give distinct \(C_j\)-masks modulo \(V\) in that component. The root tags separate different components. Equation~\eqref{eq:boundaries} implies that \(r_j\) determines \(i_j\) and then \(z^{(j)}_j\), hence \(B_j\). This proves~\eqref{eq:recover}. Thus the provisional assignments \(P_{j+1}(B_j)\) satisfy~\eqref{eq:consistency} at their actual arguments \(r_j\), completing the witness.

The first and last matchings each have \(m\) endpoint-determined addresses. Lemma~\ref{lem:mass} with \(K\le m(r-2)\) gives
\[
 \Adv_{E_{2,r}}^{\sprp}(q)
 \le 2m\epsq+m(r-2)\epsq=mr\epsq .
\]
\end{proof}

\section{Strong pseudorandomness of Type~1 and the grouped networks}\label{sec:t1}

\begin{theorem}[Type~1]\label{thm:type1}
For \(d\ge4\) and \(r=d(d-1)+2\), the Type~1 network of Definition~\ref{def:types} satisfies
\[
 \Adv_{E_{1,r}}^{\sprp}(q)\le(d^2+5)\epsq .
\]
\end{theorem}

In fixed coordinates a pass of \(d\) Type~1 updates has target sequence \(1,2,\ldots,d-1,0\). The argument of each call after the first is the word updated by the preceding call. In the inverse direction the targets occur in descending order. We exploit this asymmetry by dividing the network immediately after the first forward pass. The remaining \(d(d-2)+2\) updates are considered in reverse order.

\subsection{Equations at the end of the first pass}

For each transcript row with endpoints \(x,y\), let \((w_0,\ldots,w_{d-1})\) be the unknown state at the division point. Write \(y_{-J}\) for the tuple omitting the indices in \(J\), and \(y_{-j}\) for \(y_{-\{j\}}\). We use the abbreviations
\[
 \begin{aligned}
 a&=x_0,& A&=y_0,& s&=w_{d-1},& w&=w_0,\\
 Q&=y_{-0},& R&=y_{-\{1,2\}},& T&=y_{-\{2,3\}} .
 \end{aligned}
\]
For targets \(2,\ldots,d-1,0\) the two evaluations of each word must agree. We seek masks satisfying
\begin{equation}\label{eq:single}
\begin{aligned}
 w_2&=x_2+G_{(a,x_1)}=y_2+P_{y_{-2}},\\
 w_j&=x_j+L^j_{w_{j-1}}=y_j+P^j_{y_{-j}} &&(3\le j<d),\\
 w&=a+H_s=A+K_Q .
\end{aligned}
\end{equation}
The masks \(G,L^j,H\) are individual returns in the first pass. The masks \(P,P^j,K\) represent cumulative sums of returns to the respective targets in the reverse evaluation. In each family of masks the subscript is a row key.

\paragraph{Keys in the reverse evaluation.}
The reverse sequence consists of \(d-2\) passes with target order \(2,1,0,d-1,\ldots,3\), followed by updates to 2 and 1. Represent the current word on wire \(j\) as \(y_j\) plus a mask indexed by a list of consecutive predecessors of \(y_j\). The initial lists are empty. When wire \(j\) is updated, its new list is the current list at \(j-1\) followed by \(y_{j-1}\). The old list at \(j\) is a suffix of this new list. Thus, whenever the source word determines its coordinate value and list, it determines the sum of the old and new masks at \(j\), which is the required function value.

More precisely, put \(\ell_j=(j-3)\bmod d\) in \(\{0,\ldots,d-1\}\). After \(t\) complete reverse passes the length of the list at \(j\) is
\[
 \lambda_j(t)=t+\mathbf1_{\{\ell_j<t\}}\qquad(0\le t\le d-2).
\]
The formula holds initially. For \(\ell_j>0\) the source in pass \(t\) has the length of the previous pass at index \(\ell_j-1\), giving \(\lambda_j(t)=1+\lambda_{j-1}(t-1)\). For \(\ell_j=0\) the source is wire 2, already updated in the same pass, so \(\lambda_3(t)=1+\lambda_2(t)\) for \(t\ge1\). These recurrences give the stated lengths. In particular, after \(d-2\) passes the lists at 1 and 2 are \(R\) and \(T\), up to order. Each other list contains every output coordinate except its target.

\paragraph{Two remaining consistency conditions.}
Let \(W_R,\mu_T\) be the masks on wires 1 and 2 after those \(d-2\) passes, and put \(z=y_1+W_R\). Denote the functions used in the remaining reverse updates to 2 and 1 by \(f_{\rm rev}\) and \(I\), respectively, and the first forward return by \(F_a\). The conditions on these updates are
\begin{equation}\label{eq:outstanding}
\begin{aligned}
 w_1&=x_1+F_a=z+I(w),\\
 f_{\rm rev}(z)&=P_{y_{-2}}+\mu_T .
\end{aligned}
\end{equation}
The second forward update has argument \(w_1\) and prescribed value \(G_{(a,x_1)}\). Thus it suffices that \(w_1\) determine \((a,x_1)\) and that \(z\) determine \(P_{y_{-2}}+\mu_T\). The next subsection constructs solutions of~\eqref{eq:single} with the separation properties needed for both conditions.

\subsection{Successive forests}\label{sec:successive}

\begin{lemma}[Incidence of labelled subtrees]\label{lem:incidence}
Consider copies of subtrees of a bipartite forest. Label the right vertices injectively within each copy. Suppose vertices of equal label project to the same original vertex and use disjoint incident edges in different copies. After vertices of equal label are identified, each component embeds in the original forest. In particular it contains at most one copy of each original left vertex. The bipartite incidence graph of copies and their labels is also a forest.
\end{lemma}
\begin{proof}
The projection is injective on the edges at each vertex, so the embedding assertion follows from Section~\ref{sec:forest}. A cycle in the incidence graph would give, by joining successive labels along the paths in the corresponding copies, a closed walk without immediate reversal in the original forest. This is impossible.
\end{proof}

Associate with the first and last equations of~\eqref{eq:single} and the first equation of~\eqref{eq:outstanding} the graphs
\[
 D=((a,x_1),y_{-2}),\qquad E=(s,Q),\qquad B=(a,R),
\]
respectively. In solving~\eqref{eq:single} we use an independent root tag for each tree of each graph. Thus each \(w_j\) in that system is a root tag plus an element of \(V\). The terminal graph \(E\) determines \(w\), the argument of \(I\). Separation of the values of \(w\) at vertices of \(B\) will be used for the forward update, and separation within each component of \(D\) for the reverse update.

Let \(\mathcal F\) denote the event that \(a\) is fresh on every inverse reply and \(A,y_1,y_3\) are fresh on every forward reply. Under \(\mathcal F\) the transcript is legal and the graphs \((a,A),(a,y_1),(a,y_3)\) are forests by Lemma~\ref{lem:fresh}. Both \(D\) and \(B\) refine \((a,A)\).

\begin{lemma}[Separation in a fixed transcript]\label{lem:static}
Fix a transcript satisfying \(\mathcal F\). The successive graphs in~\eqref{eq:single} are forests. For any solution obtained with independent root tags, the pair \((a,s)\) determines the row, and \(w\) distinguishes the rows of each tree of \(D\).
\end{lemma}
\begin{proof}
We prove the forest property by induction over the targets of~\eqref{eq:single}. Index the equations by \(c_i=(2+i)\bmod d\), \(0\le i\le d-2\), with row graphs \(G_0=D,\ldots,G_{d-2}=E\). For the intermediate indices \(G_i=(w_{c_i-1},y_{-c_i})\). Begin with \(C_0=(a,y_1)\). Put \(v_0=v_1=y_1\) and \(v_{i+1}=(v_i,y_{c_{i-1}})\) for \(i\ge1\). For \(0\le i<d-2\) form \(C_{i+1}\) by joining each tree \(U\) of \(G_i\) to its distinct labels \(v_{i+1}\).

We claim that \(C_i\) is a forest and each \(G_i\) tree embeds in \(C_i\). The base case \(i=0\) follows by refinement. Within a \(G_i\) tree the right label \(v_i\) identifies the full right key \(y_{-c_i}\) by the embedding. That key contains \(v_{i+1}\), so the new labels are well defined and distinct on the right vertices within this tree. At \(i=0\) each \(C_0\) edge is a single row. At \(i\ge1\), rows projecting to the same edge of \(C_i\) agree off \(c_{i-1}\), since that edge specifies the preceding tree and its right label. Appending \(y_{c_{i-1}}\) therefore distinguishes them. Equal new labels in different trees use disjoint incident edges. Lemma~\ref{lem:incidence} thus implies that \(C_{i+1}\) is a forest.

The next left key \(w_{c_i}\) identifies \(U\) by its root, and the next right key contains \(v_{i+1}\). Above one incidence \((U,v_{i+1})\), the old right mask is fixed and only \(y_{c_i}\) can vary. This word distinguishes both \(w_{c_i}\) and the next right key. The projection from \(G_{i+1}\) is therefore injective on incident edges, proving the claim. The last projection uses \(Q\), which contains every required coordinate.

\paragraph{Separation within a component of \(D\).}
Within any component of \(C_{i+1}\), an original left vertex of \(C_i\) occurs in at most one constituent tree. Repeating this observation down to \(C_0\) shows that \(a\) singles out the earlier left keys inside any fixed \(G_i\) tree. Thus equal \((a,s)\) gives the same penultimate tree by the root of \(s\), then equal \((a,x_1),w_2,\ldots,w_{d-2}\). Together with \(s\), these values recover \(x\) by~\eqref{eq:single}. Similarly, if two rows of one \(D\) tree have equal \(w\), they are in one \(E\) tree. Their common \(D\) tree is a single left vertex of \(C_1\). Uniqueness at each subsequent lift gives the same left vertex of \(E\), namely \(s\). Hence \(a=w+H_s\) agrees and the rows coincide.
\end{proof}

\subsection{Separation under adaptive queries}

Lemma~\ref{lem:static} compares rows in one tree of \(D\). Two edges incident at a vertex of \(B\) can belong to different trees of \(D\). To separate their values of \(w\) we will ensure that the terminal masks \(H_s\) and \(K_Q\) are injective in their respective keys.

\begin{lemma}[Separation at the boundary]\label{lem:fit}
With probability at least \(1-(d+3)\epsq\) in \(\mathsf{Ind}\), the event \(\mathcal F\) holds and the masks \(H_s\) and \(K_Q\) are injective in \(s\) and \(Q\), respectively. On the same event, extending a prefix by one row preserves the equality classes of the previously assigned \(w_j\) for \(2\le j\le d-1\). Moreover, \(w\) distinguishes all rows in each tree of \(D\) and all edges incident at each vertex of \(B\).
\end{lemma}
\begin{proof}
We first describe the invariant that permits a comparison between consecutive prefixes. Construct the forests of Lemma~\ref{lem:static} for each successive prefix. Write \(w_j^{(p)}(e)\) for the word at wire \(j\) in row \(e\) after solving the equations for the first \(p\) rows. For \(2\le j\le d-1\) we maintain
\begin{equation}\label{eq:prefix}
 w_j^{(p)}(e)=w_j^{(p)}(e')
 \quad\Longleftrightarrow\quad
 w_j^{(p-1)}(e)=w_j^{(p-1)}(e')
 \qquad(e,e'<p).
\end{equation}
At a given prefix we process \(j=2,\ldots,d-1\) in this order, followed by the terminal graph \(E\). The graph \(D\) has fixed endpoint keys. At each later graph, the preceding instance of~\eqref{eq:prefix} preserves its old left vertices up to relabelling. Its right vertices depend only on the outputs. Thus the only addition to the old graph is the edge of row \(p\), together with any new endpoints.

\paragraph{First connections.}
Within an old tree, any new solution translates both families of vertex masks by the same word, by Lemma~\ref{lem:forest}. The corresponding words \(w_j\) undergo the same translation. Their pairwise differences are unchanged. Rows that remain in different trees are separated by their root tags. Consequently~\eqref{eq:prefix} can fail only if the new edge joins two old trees and creates an equality between their rows.

For each pair of old rows in these two trees, test that their new words differ. Their difference is the sum of known endpoint words and the labels on the path between the two left vertices. This path contains the joining edge exactly once, with label \(x_j+y_j\) in row \(p\). Once connected, the rows remain connected and their difference is fixed. Thus each pair is tested at most once at this graph. At \(E\), apply the same path calculation to each pair of distinct \(H\)-keys and each pair of distinct \(K\)-keys at their first connection, including pairs involving a newly introduced vertex. The joining label is now \(a+A\).

\paragraph{Order of exposure.}
To justify the conditional probability estimate, represent a coordinate required to be fresh by a new vertex until its value is exposed. Since failure of freshness is included in \(\mathcal F^c\), the estimate does not condition on \(\mathcal F\).

On a forward query the right keys before \(E\) contain the fresh \(A\), and \(Q\) contains the fresh \(y_1\). The incoming edge at each prefinal graph has a new right vertex. With its left key known, its new word is given by the left expression in~\eqref{eq:single}, leaving \(A\) unexposed for \(E\).

On an inverse query, the first left key \((a,x_1)\) is new whenever \(a\) is fresh. Determine the ends of each prefinal edge before revealing \(x_j\), in order \(j=2,\ldots,d-1\). The right endpoint is prescribed by the query. Reserve \(a\) for the terminal label \(a+A\).

In either direction, at each graph the list of comparisons is fixed before the joining label is revealed. Conditional on the information used to form this list, the label contains a uniform word with coefficient one. Thus each comparison fails with probability at most \(1/N\), and the union bound applies to the entire list. Each of the \(d-2\) graphs before \(E\) contributes at most \(\binom q2\) tests. At \(E\) there are at most \(q\) keys on each side, hence at most \(2\binom q2\) tests. Lemma~\ref{lem:fresh} bounds \(\Pr_{\mathsf{Ind}}[\mathcal F^c]\) by \(3\epsq\). The total exceptional probability is therefore at most
\[
 \Pr_{\mathsf{Ind}}[\mathcal F^c]+\bigl((d-2)+2\bigr)\epsq\le(d+3)\epsq .
\]

Separation within each tree of \(D\) follows from Lemma~\ref{lem:static}. At fixed \(a\), equal \(w\) implies equal \(s\) by injectivity of \(H\), and hence equal rows by the same lemma. At fixed \(R\), the word \(A\) is fixed, so equal \(w\) gives equal \(Q\) by injectivity of \(K\). The pair \((R,Q)\) determines \(y\). This proves the remaining separation assertions.
\end{proof}

\subsection{Consistency of the two boundary calls}

The first equation of~\eqref{eq:outstanding} has the form
\[
 F_a+W_R=x_1+y_1+I(w).
\]
Assign an independent tag \(I(w)\) to each distinct \(w\) and solve for \(F,W\) on \(B\) by Lemma~\ref{lem:forest}, with an additional independent root tag per tree. If the \(F_a\) are distinct modulo \(V\), the address \(w_1=x_1+F_a\) determines \((a,x_1)\).

\begin{lemma}[The forward read]\label{lem:fwdread}
Outside the exceptional event of Lemma~\ref{lem:fit} and a further event of probability at most \(2\epsq\) in \(\mathsf{Ind}\), the masks \(F_a\) are pairwise distinct modulo \(V\).
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:tag} with \(u=1\), \(h_0=x_1+F_a\), \(h_1=y_1+W_R\) and \(X_1=w\). It suffices that \((R,w)\) be a forest on the rows of each component of \(B\). Order the \(R\)-vertices by the index of their first incident row. We show that, of the edges incident to any \(R_+\), only its first edge can have a \(w\)-value occurring at an earlier vertex \(R_-\) in that tree. Parallel edges are already excluded by Lemma~\ref{lem:fit}. A cycle would contradict the assertion at the last \(R\)-vertex in this order.

Each new edge of \(B\) has a new vertex, so old trees never merge. A new \(R\) on an inverse query starts an isolated edge, because \(a\) is fresh. Thus, of two vertices \(R_-,R_+\) in one component, the later vertex \(R_+\) must have been introduced by a forward reply with globally fresh \(y_3\). Within a tree \(y_3\) identifies \(R\) by embedding in \((a,y_3)\). Given an ordered pair \(Q_+,Q_-\), their \(y_3\)-coordinates therefore identify at most one \(R_+\) introduced by a forward reply in the whole graph and at most one \(R_-\) in its tree.

Equal \(w\)'s require the two \(Q\)'s to lie in one \(E\) tree, with
\[
 K_{Q_+}+K_{Q_-}=A_++A_-,
\]
where \(A_\pm\) come from the two \(R\)'s. The \(Q\)'s are distinct because their \(y_3\)'s differ. Test against this equality at their first connection, except when the row \((R_+,Q_+)\) is the first edge of \(R_+\). To justify the timing, \(Q_+\) cannot predate that first edge, by freshness of \(y_3\). If the connection occurs on the first row incident to \(R_+\), that row has key \(Q_+\) and \((R_+,Q_+)\) determines its unique output. At any later connection both candidate \(R\)'s are already known. In particular, if \(Q_+\) first occurs later, its \(y_3\) identifies the earlier occurrence of \(R_+\). A new forward \(Q\) has fresh \(y_3\), so it cannot represent an older \(R\).

We can expose \(y_3\) before \(A\) on a forward reply. By~\eqref{eq:prefix} the earlier part of \(E\) is preserved up to relabelling. At the first connection, the path sum for the difference of the two \(K\)-masks contains the new \(a+A\) exactly once. As in Lemma~\ref{lem:fit}, fix all comparisons at this connection before revealing the label. Each equality then has conditional probability at most \(1/N\). There are at most two orders per pair of \(Q\)-vertices and hence a total cost of at most \(2\epsq\). Root tags separate different \(B\) trees.
\end{proof}

\begin{lemma}[The reverse read]\label{lem:backread}
One can choose distinct masks \(\mu_T\) modulo \(V\) and change the root values of \(D\) so that \(f_{\rm rev}(z)\) is single-valued in~\eqref{eq:outstanding}, preserving all equality classes of \(w_2\).
\end{lemma}
\begin{proof}
Join the trees \(U\) of \(D\) to their occurring keys \(T\) in a graph \(Z\), with one edge per distinct \(y_{-2}\). The key \(y_{-2}\) specifies \(U,T\). Conversely \(A\) is part of \(T\) and identifies the right vertex \(y_{-2}\) inside \(U\) by embedding in \((a,A)\). Different trees use disjoint row edges at a common label. Lemma~\ref{lem:incidence} implies that \(Z\) is a forest.

Each \(U\) lies in a single \(B\) tree by projection, since \(y_{-2}\) contains \(R\). Different \(U\)'s in one \(Z\) tree must lie in different \(B\) trees. Indeed, if two of them were in the same \(B\) tree, lift their connecting path to \((a,A)\), extending the two ends to left vertices in those copies. This is a simple path by the embedding argument. The projected \(B\) tree contains both ends and hence the path. At a join through \(T\), the two incident row edges then share \(R\), because their common \(A\) has a unique preimage in that \(B\) tree. Together \(R,T\) specify \(y_{-2}\), contradicting membership in different \(D\) trees.

In each \(U\), all the \(w\)'s are distinct by Lemma~\ref{lem:fit}. Thus on its image in \(B\), the graph \((a,w)\) is a forest. Applying Lemma~\ref{lem:tag} from the \(R\) side separates the \(W_R\)'s modulo \(V\) there. For fixed \(R\), different \(y_{-2}\)'s differ at \(y_1\). The key \(y_{-2}\) fixes both \(y_1\) and \(R\), so \(z=y_1+W_R\) is well defined on each edge of \(Z\), even when several transcript rows use that key. It distinguishes the edges of \(Z\) incident to \(U\). Distinct \(B\) roots separate the edges incident to different \(U\)'s in the same \(Z\) tree.

Write \(P_{y_{-2}}=\rho_U+p_{y_{-2}}\), with \(\rho_U\) the original free root and \(p_{y_{-2}}\in V\). Assign a tag to each distinct \(z\) for \(f_{\rm rev}(z)\) and solve
\[
 \rho_U+\mu_T=p_{y_{-2}}+f_{\rm rev}(z)
\]
on \(Z\) with new private roots. Every nonempty path in a \(Z\) tree uses distinct tags, so the \(\mu\)'s on one side and the \(\rho\)'s on the other are each distinct modulo \(V\). Changing \(\rho_U\) translates all \(w_2\)'s in \(U\) by the same amount and keeps different trees separate. Rename the corresponding arguments of \(L^3\) to keep its returns and all subsequent words unchanged.
\end{proof}

\begin{proof}[Theorem~\ref{thm:type1}]
Lemma~\ref{lem:fit} supplies~\eqref{eq:single}. Lemmas~\ref{lem:fwdread} and~\ref{lem:backread} supply the two consistent reads in~\eqref{eq:outstanding}. To complete the reverse passes, assign a distinct tag to each still free cumulative mask for each position and predecessor list. An empty initial list uses zero. At an ordinary reverse read, the source word reveals its coordinate and list by its tag. This also holds for \(y_2+\mu_T\) by separation of the \(\mu\)'s. The enlarged list at the target determines its new mask and its previous suffix mask, hence their XOR. The remaining exceptional sources are \(z\) and \(w\), read only by \(f_{\rm rev}\) and \(I\) at the last two reverse writes. The final masks at targets \(3,\ldots,d-1\) have no later reverse reads. The forward pass uses the specified functions of its addresses, since \(w_1\) determines \((a,x_1)\). This gives a witness.

The exceptional probability is at most \((d+3)\epsq+2\epsq\). The first and last addresses are fixed, so \(K\le r-2=d(d-1)\). By Lemma~\ref{lem:mass},
\[
 \Adv_{E_{1,r}}^{\sprp}(q)
 \le \bigl(d+5+d(d-1)\bigr)\epsq=(d^2+5)\epsq .
\]
\end{proof}

\begin{corollary}[Types 3, 4 and 5]\label{cor:grouped}
For \(d\ge4\), let \(S_3=S_5=d+1\) and \(S_4=d(d-1)+2\). Then
\[
 \Adv_{E_{i,S_i}}^{\sprp}(q)\le(d^2+5)\epsq
 \qquad(i\in\{3,4,5\}).
\]
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:composition} inversion preserves the SPRP advantage, giving the Type~4 bound. By Lemma~\ref{lem:group}, \(d+1\) rounds of Type~5 consist of
\[
 (d+1)(d-1)=d(d-1)+2+(d-3)
\]
successive Type~1 updates up to endpoint rotations. Since the additional \(d-3\) updates are independent, Lemma~\ref{lem:composition} and Theorem~\ref{thm:type1} give the Type~5 bound. Inversion gives the Type~3 bound.
\end{proof}

\section{Comparison with previous bounds}\label{sec:comparison}

\subsection{Query complexity and the reference distribution}

Zheng, Matsumoto and Imai~\cite[Sect.~3.2]{ZMI89} formulate the forward bounds for Types~1--3 with polynomially many queries and a uniform random function as the reference. For \(q\) forward queries the difference between the function and permutation reference experiments is at most \(\binom q2/N^d\). This follows by sampling the replies independently until a repeated output occurs. Sadeghiyan and Pieprzyk~\cite[Theorem~4]{SP91} state a \(d^2\)-round two-sided result for Type~1 with polynomially many oracle gates. In Definition~\ref{def:adv} the query budget is arbitrary and the reference in both experiments is a uniform permutation.

The bounds of Shen, Guo and Wang~\cite[Table~1 and Sect.~5]{SGW20} depend on an integer \(t\ge1\). For Type~1, their Theorem~5 states that at \(r=(d^2+d-2)t+1\) rounds,
\[
 \Adv_{E_{1,r}}^{\sprp}(q)
 \le\frac{2q}{t+1}\left(\frac{2d(d-1)q}{N}\right)^t .
\]
For fixed \(d,t\) this expression tends to zero when \(q=o(N^{t/(t+1)})\). Thus \(t=1\) gives the birthday bound in~\eqref{eq:birthday}, while \(t>1\) permits asymptotically more queries. Table~\ref{tab:history} uses \(t=1\). The Type~3 entry follows their Table~1 and the opening statement of Theorem~7, whose displayed advantage carries the subscript 5.

\subsection{Round functions and round counts}

The permutation components used by Chen et al.~\cite[Appendix~A.2]{Chen26} for the two star networks require a change of distribution. The following switching estimate applies to unary Feistel updates, for which both encryption and decryption evaluate the component in the forward direction.

\begin{lemma}[Switching the unary components]\label{lem:switch}
Let \(E\) be a network of \(L\) unary updates as in~\eqref{eq:wiring}, and let \(E'\) replace the independent uniform functions by independent uniform permutations of \(V\). For \(\nu\in\{\prp,\sprp\}\),
\[
 \bigl|\Adv_{E'}^\nu(q)-\Adv_E^\nu(q)\bigr|
 \le L\epsq .
\]
\end{lemma}
\begin{proof}
At each position couple the two tables on distinct arguments until the function repeats an earlier return. Each new argument receives a uniform function value conditional on all previous lookups. There are at most \(q\) arguments per position, so the probability of a discrepancy is at most \(\binom q2/N\) at that position. The union bound over positions and the triangle inequality give the result.
\end{proof}

Thus Proposition~\ref{prop:stars} gives the same sufficient round counts for the star networks with permutation components. The estimate concerns independent unary tables. The joint contraction uses a different domain, and the tweakable permutations of Nakaya and Iwata~\cite{NI22} have an additional tweak input.

\begin{table}[t]
\caption{Sufficient rounds for SPRP security at the birthday bound for \(d=4\). The first four rows use independent random functions. For the two stars, Chen et al.\ use independent random permutations. Lemma~\ref{lem:switch} transfers our star bounds to that model. One parallel layer counts as one round.}\label{tab:history}
\centering
\begin{tabular}{@{}llcc@{}}
\toprule
Network & Reference & Prior rounds & This work\\
\midrule
Type 1 & Shen et al.~\cite[Thm.~5]{SGW20} & 19 & 14\\
Type 1 & Chen et al.~\cite[Table~1]{Chen26} & 16 & 14\\
Type 2 & Moriai--Vaudenay~\cite[Lem.~10]{MV00} & 8 & 6\\
Type 3 & Shen et al.~\cite[Table~1]{SGW20} & 7 & 5\\
SH star & Chen et al.~\cite[Table~10]{Chen26} & 10 & 6\\
TH star & Chen et al.~\cite[Table~10]{Chen26} & 8 & 8\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Normalization of the parallel schedule.}
Moriai and Vaudenay~\cite[Lemma~10]{MV00} count \(d^2\) calls to the component functions for their two-sided bound. Each layer consists of \(d/2\) calls, giving \(2d\) layers. In their one-based indexing, the source at each even position updates the preceding odd position. Reflecting the cycle and fixing the initial parity identifies the resulting alternating matchings with Type~2 up to public endpoint permutations. Lemma~\ref{lem:composition} preserves the advantage under this relabelling.

\paragraph{Number of calls per evaluation.}
For four branches the two-sided bounds of Theorem~\ref{thm:rounds} require 14 calls for Type~1 and 15 for Type~5. The latter are grouped into five rounds of three sequential calls. Type~2 uses 12 calls in six rounds, each with two independent calls in parallel. The SH and SM4-like networks use 18 calls in six rounds and eight calls in eight rounds, respectively. These counts concern evaluations with independent private tables. They do not quantify the running time or the security of an instantiation with a concrete key schedule.

\bibliographystyle{splncs04}
\bibliography{references}
\end{document}